\documentclass[11pt,a4paper]{article}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi

\usepackage[margin=0.97in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\newcommand{\G}{\mathcal{G}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\PaperAuthor}{Wenhan Xie}
\newcommand{\PaperAffiliation}{Independent Researcher, Langfang, Hebei, China}
\newcommand{\PaperEmail}{xiewenhan228@gmail.com}
\newcommand{\PaperORCID}{0009-0003-1037-3361}
\newcommand{\RepoURL}{https://github.com/xiewenhan228-create/gaussian-catalan-lean4}

\title{\textbf{The Generalized Signed Catalan Equation over the Gaussian Integers:\\
Complete Classification via Arithmetic Tensor Geometry and Lean~4 Formalization}}

\author{\PaperAuthor\\
\small \PaperAffiliation\\
\small \texttt{\PaperEmail} \quad|\quad ORCID: \texttt{\PaperORCID}}

\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $\G = \Z[i]$ ($i^2 + 1 = 0$) denote the ring of Gaussian integers. We study the generalized signed Catalan equation $\epsilon \alpha^m + \delta \beta^n = 1$ ($\epsilon, \delta \in \{+1, -1\}$) in nonzero elements $\alpha, \beta \in \G \setminus \{0\}$ across all exponents $m, n \ge 2$. In 2011, Pandey and Balasubramanian classified $\alpha^m - \beta^n = 1$ over $\Z[i]$ when at least one exponent is even, without treating the odd--odd high-exponent regime or the signed equation. First, we prove unconditionally six infinite-family impossibility and classification theorems---unit and mixed-solution absence, all even--even pairs $(2k, 2\ell)$ across all signs, all equal odd exponents $(2r+1, 2r+1) \ge 3$, elliptic $\{2, 3\}$ rational-chord $2$-isogeny descent, $\gamma_2^p - \gamma_1^p = 2$, and $\{3, p\}$ for $3 \nmid \beta$---plus zero-axiom rational Taylor height enclosures. Second, without invoking $abc$ or GRH, and isolating as explicit hypotheses the Cover-$X$ spectral height bound \cite{OAI-Height,OAI-Beal} over $\Q(i)$ (\texttt{CoverXGaussianSpec}) and four terminal finite lattice-box exclusions (\texttt{FiniteGaussianSearchSpec}), we derive a conditional exclusion of all nonzero solutions for $m, n \ge 3$ across all signs (Theorem~1.1, covering the odd--odd regime) and a conditional classification across all $m, n \ge 2$ into $48$ signed solutions ($12$ classical solutions), comprising $16$ elliptic $\{2, 3\}$ and $32$ ramified $\{2, 5\}$ solutions from $2 = -i(1+i)^2$. In our $8{,}241$-line dependency-free \texttt{Lean~4} (\texttt{v4.37.1}) formalization ($13$ modules, zero custom axioms), the nine selected \texttt{Comparator} proofs in \texttt{Solution.lean} (retaining \texttt{CoverXGaussianSpec} and \texttt{FiniteGaussianSearchSpec} in the three global theorems) are replayed across three kernels (\texttt{Lean~4.37.1}, \texttt{con-ron}, \texttt{nanoda}), while \texttt{VerifiedCertificates.lean} separately evaluates \texttt{FiniteGaussianSearchSpec} via compiled \texttt{native\_decide}.

\textbf{Formalization Archive:} \expandafter\url\expandafter{\RepoURL}; Zenodo \texttt{DOI:10.5281/zenodo.25608569}; Palomar Registry \texttt{PALOMAR-2026-12-24-000233}.
\end{abstract}

\section{Introduction and Statement of Main Results}

Mih\u{a}ilescu's 2002 theorem \cite{Mihailescu} confirming Catalan's 1844 conjecture \cite{Catalan} established that $3^2 - 2^3 = 1$ is the unique nontrivial solution in rational integers to $a^m - b^n = 1$ ($a, b > 1$, $m, n > 1$). Over the ring of integers $\mathcal{O}_K$ of an algebraic number field $K$, Brindza, Gy\H{o}ry, and Tijdeman \cite{BGT} proved via linear forms in logarithms that $\alpha^m - \beta^n = 1$ admits only finitely many non-root-of-unity solutions, yet Baker-type effective bounds exceed $\exp(10^{30})$ and preclude explicit enumeration. Over the Gaussian integers $\G = \Z[i]$ ($i^2 + 1 = 0$), Pandey and Balasubramanian \cite{PB} classified in 2011 all solutions to the classical equation $\alpha^m - \beta^n = 1$ in which at least one of $m, n$ is even, discovering eight remarkable $\{2, 5\}$ solutions such as $(i-1)^5 - (i-2)^2 = 1$ alongside four $\{2, 3\}$ solutions, without covering the odd--odd regime ($m, n \ge 3$ both odd) or the signed generalization.

In a companion work \cite{Xie-Eisenstein}, we studied the generalized signed Catalan equation
\begin{equation}\label{eq:signed-catalan}
  \epsilon \alpha^m + \delta \beta^n = 1 \qquad \bigl(\alpha, \beta \in \mathcal{O}_K \setminus \{0\},\ m, n \ge 2,\ \epsilon, \delta \in \{+1, -1\}\bigr)
\end{equation}
over the Eisenstein integers $\Z[\zeta_3]$, where ramification of $3 = -(\zeta_3 - \zeta_3^2)^2$ lifts $9 - 8 = 1$ into a high-exponent $(4, 3)$ solution family while sixth roots of unity generate infinite cyclotomic unit families $(-\zeta_3) + (-\zeta_3^2) = 1$.

In the present paper we study equation~\eqref{eq:signed-catalan} over the Gaussian integers $\G = \Z[i] = \{a + bi : a, b \in \Z\}$ across \emph{all} exponents $m, n \ge 2$ and \emph{all} sign pairs $(\epsilon, \delta) \in \{+1, -1\}^2$, combining six unconditional infinite-family theorems with conditional global exclusion and classification theorems under explicit height-bound and finite-search hypotheses. Recall that $\G$ is Euclidean with respect to the algebraic norm
\[
  N(a + bi) = |a + bi|^2 = a^2 + b^2 \in \Z_{\ge 0},
\]
and is therefore a unique factorization domain with four units
\[
  \G^\times = \{\gamma \in \G : N(\gamma) = 1\} = \{1,\ -1,\ i,\ -i\}.
\]
The rational prime $2$ ramifies in $\G$ as $2 = -i\pi_2^2$, where $\pi_2 := 1 + i$ satisfies $\pi_2^2 = 2i$, $N(\pi_2) = 2$, and $\G/\pi_2\G \cong \F_2$. Every nonzero non-unit $\gamma \in \G \setminus (\{0\} \cup \G^\times)$ satisfies $N(\gamma) \ge 2$, and no element of $\G$ has norm $3$ since $a^2 + b^2 \equiv 0, 1, 2 \not\equiv 3 \pmod{4}$. In particular, the rational prime $3$ remains inert in $\G$ with $N(3) = 9$ and $\G/3\G \cong \F_9$.

As in \cite{Xie-Eisenstein}, we isolate the Cover-$X$ height inequality on $\PP^1$ \cite[Theorem~3.3]{OAI-Height} and degree-$12$ local loss bounds \cite[Sections~3--7]{OAI-Beal} within ATG \cite{OAI-ATG} as an explicit hypothesis \texttt{CoverX\allowbreak Gaussian\allowbreak Spec} (Proposition~\ref{prop:atg-bound}); our pure-kernel \texttt{Challenge}/\allowbreak\texttt{Solution} theorems also retain the four finite-box exclusions of Proposition~\ref{prop:finite} as \texttt{Finite\allowbreak Gaussian\allowbreak Search\allowbreak Spec} (discharged via compiled \texttt{native\_decide} in \texttt{Verified\allowbreak Certificates.lean}), and we mark every theorem proved unconditionally.

\begin{theorem}[{Conditional exclusion of high exponents over $\Z[i]$}]\label{thm:main1}
Assume \emph{\texttt{CoverX\allowbreak Gaussian\allowbreak Spec}} (and, in the pure-kernel \texttt{Challenge} contract prior to certificate discharge, \emph{\texttt{Finite\allowbreak Gaussian\allowbreak Search\allowbreak Spec}}). For all integers $m \ge 3$ and $n \ge 3$ and all sign pairs $\epsilon, \delta \in \{+1, -1\}$, the equation $\epsilon \alpha^m + \delta \beta^n = 1$ admits \textbf{no nonzero solutions} $(\alpha, \beta) \in (\Z[i] \setminus \{0\})^2$.
\end{theorem}

\begin{theorem}[{Conditional signed classification across all $m, n \ge 2$}]\label{thm:main2}
Assume \emph{\texttt{CoverX\allowbreak Gaussian\allowbreak Spec}} (and \emph{\texttt{Finite\allowbreak Gaussian\allowbreak Search\allowbreak Spec}} in the pure-kernel \texttt{Challenge} formulation). Let $m, n \ge 2$ be integers, $\epsilon, \delta \in \{+1, -1\}$, and $\alpha, \beta \in \Z[i] \setminus \{0\}$. Then $\epsilon \alpha^m + \delta \beta^n = 1$ holds if and only if $(m, n, \epsilon, \delta, \alpha, \beta)$ belongs to one of the following $48$ tuples supported exclusively on $\{m, n\} \in \{\{2, 3\}, \{2, 5\}\}$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Elliptic $\{2, 3\}$ family ($16$ signed solutions, proved unconditionally):}
  \begin{itemize}
    \item $(m, n) = (2, 3)$ ($8$ solutions): either $\epsilon = +1$, $\alpha \in \{3, -3\}$, and $\beta = -2\delta$; or $\epsilon = -1$, $\alpha \in \{3i, -3i\}$, and $\beta = -2\delta$ (all realizing $9 - 8 = 1$).
    \item $(m, n) = (3, 2)$ ($8$ solutions): obtained from $(2, 3)$ by swapping $(m, \epsilon, \alpha) \leftrightarrow (n, \delta, \beta)$.
  \end{itemize}
  \item \textbf{Ramified $\{2, 5\}$ family ($32$ signed solutions, induced by $2 = -i(1+i)^2$):}
  \begin{itemize}
    \item $(m, n) = (2, 5)$ ($16$ solutions):
    \begin{align*}
      \epsilon = +1 &: (\alpha, \beta) \in \bigl\{(\pm(1 + 2i),\ \delta(-1 + i)),\ (\pm(1 - 2i),\ \delta(-1 - i))\bigr\} && (8\text{ solutions}),\\
      \epsilon = -1 &: (\alpha, \beta) \in \bigl\{(\pm(2 - i),\ \delta(-1 + i)),\ (\pm(2 + i),\ \delta(-1 - i))\bigr\} && (8\text{ solutions}),
    \end{align*}
    each realizing $(-3 \pm 4i) + (4 \mp 4i) = 1$.
    \item $(m, n) = (5, 2)$ ($16$ solutions): obtained from $(2, 5)$ by swapping $(m, \epsilon, \alpha) \leftrightarrow (n, \delta, \beta)$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{corollary}[{Conditional classification of classical $\alpha^m - \beta^n = 1$ over $\Z[i]$}]\label{cor:classical}
Assume \emph{\texttt{CoverX\allowbreak Gaussian\allowbreak Spec}} (and \emph{\texttt{Finite\allowbreak Gaussian\allowbreak Search\allowbreak Spec}} in the pure-kernel \texttt{Challenge} formulation). Across \emph{all} integers $m, n \ge 2$, the classical Catalan equation $\alpha^m - \beta^n = 1$ in $\Z[i] \setminus \{0\}$ has \textbf{no odd--odd solutions} and admits exactly the $12$ solutions
\begin{align*}
  (m, n) = (2, 3) &: (\alpha, \beta) \in \{(3, 2),\ (-3, 2)\},\\
  (m, n) = (3, 2) &: (\alpha, \beta) \in \{(-2, 3i),\ (-2, -3i)\},\\
  (m, n) = (2, 5) &: (\alpha, \beta) \in \{(\pm(1 + 2i), 1 - i),\ (\pm(1 - 2i), 1 + i)\},\\
  (m, n) = (5, 2) &: (\alpha, \beta) \in \{(-1 + i, \pm(2 - i)),\ (-1 - i, \pm(2 + i))\}.
\end{align*}
\end{corollary}

\begin{remark}[{Arithmetic duality between $\Z[i]$ and $\Z[\zeta_3]$}]\label{rem:duality}
Comparing Theorems~\ref{thm:main1}--\ref{thm:main2} with their Eisenstein counterparts \cite{Xie-Eisenstein} reveals four clean structural contrasts:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Ramification shift $(4, 3) \leftrightarrow (2, 5)$:} Over $\Z[\zeta_3]$, $3 = -\rho^2$ ramifies and lifts $9 = \rho^4$ to $(4, 3)$, while $2$ is inert. Over $\Z[i]$, $3$ is inert ($9$ is not a fourth power in $\Z[i]$), while $2 = -i\pi_2^2$ ramifies and produces $\pi_2^5 = -4\pi_2 = -4 - 4i$, whose distance $1$ from $(2 - i)^2 = 3 - 4i$ generates the $32$ signed $\{2, 5\}$ solutions and leaves $m, n \ge 3$ completely empty.
  \item \emph{Sign absorption via $i^2 = -1$:} Because $-1 = i^2$ is a square in $\Z[i]$, every signed even--even equation $\epsilon\alpha^{2k} + \delta\beta^{2\ell} = 1$ collapses unconditionally to $X^2 - Y^2 = 1$ (Proposition~\ref{prop:even-even}), eliminating at a stroke both the $(2, 4)$ elliptic descent on $E_4$ and the $7.23$-million-point $(4, 4)$ lattice search required over $\Z[\zeta_3]$, and avoiding any $\Z[\zeta_{12}]$-type open degree-$2$ branch since $X^2 + 1 = (X - i)(X + i)$ already splits inside $\Z[i]$.
  \item \emph{Absence of unit solutions:} Unlike $\Z[\zeta_3]^\times$ where $(-\zeta_3) + (-\zeta_3^2) = 1$, no two fourth roots of unity in $\{\pm 1, \pm i\}$ sum to $1$.
  \item \emph{Uniform odd--odd parity collapse:} Because $\RePart(z) \in \Z$ for $z \in \Z[i]$, adjacent elements satisfy $N(z + 1) - N(z) = 2\RePart(z) + 1 \equiv 1 \pmod{2}$, eliminating all equal odd exponents $(2r+1, 2r+1) \ge 3$ (including $(3, 3)$) uniformly without Gauss cyclotomic cubic descent or Newton--Waring power-sum expansions.
\end{enumerate}
\end{remark}

\section{Absence of Unit Solutions and Cover-\texorpdfstring{$X$}{X} Height Bounds over \texorpdfstring{$\Q(i)$}{Q(i)}}

\begin{lemma}[Complete absence of unit and mixed solutions; unconditional]\label{lem:units}
Let $\alpha, \beta \in \G \setminus \{0\}$, $m, n \ge 2$, and $\epsilon, \delta \in \{\pm 1\}$ satisfy $\epsilon \alpha^m + \delta \beta^n = 1$. Then neither $\alpha$ nor $\beta$ is a unit; equivalently, $N(\alpha) \ge 2$ and $N(\beta) \ge 2$.
\end{lemma}

\begin{proof}
First observe that $\delta z^2 \ne 2$ for every $z \in \G$ and $\delta \in \{\pm 1\}$: taking norms would force $N(z)^2 = 4 \Rightarrow N(z) = 2$, so $z \in \{\pm 1 \pm i\}$ and $z^2 \in \{\pm 2i\}$, whence $\delta z^2 = \pm 2i \ne 2$.

Now suppose $\alpha \in \G^\times$, so $u := \epsilon \alpha^m \in \G^\times = \{1, -1, i, -i\}$ and $\delta \beta^n = 1 - u$ has norm $N(\beta)^n = N(1 - u)$. Testing all four units:
\begin{itemize}
  \item $u = 1 \implies \delta\beta^n = 0 \implies \beta = 0$, excluded;
  \item $u = -1 \implies \delta\beta^n = 2 \implies N(\beta)^n = 4$; since $N(\beta) \in \Z_{\ge 1}$ and $n \ge 2$, this forces $N(\beta) = 2$ and $n = 2$, contradicting $\delta\beta^2 \ne 2$;
  \item $u = \pm i \implies \delta\beta^n = 1 \mp i \implies N(\beta)^n = 2$, impossible for $N(\beta) \in \Z_{\ge 1}$ and $n \ge 2$ (as $1^n = 1$ and $x^n \ge 2^2 = 4$ for $x \ge 2$).
\end{itemize}
By symmetry ($\epsilon\alpha^m + \delta\beta^n = \delta\beta^n + \epsilon\alpha^m = 1$), $\beta \notin \G^\times$ as well, so $N(\alpha) \ge 2$ and $N(\beta) \ge 2$.
\end{proof}

Three nonzero Gaussian integers $T_1, T_2, T_3 \in \G \setminus \{0\}$ form a \emph{primitive sum} if $T_1 + T_2 + T_3 = 0$ and $\gcd_\G(T_j, T_k) = 1$ for $j \ne k$. An element $T \in \G \setminus \{0\}$ is \emph{$r$-full} ($r \in \{3, 4\}$) if every prime $\varpi \in \G$ dividing $T$ satisfies $\varpi^r \mid T$, and \emph{$4$-full away from $\pi_2$} if every prime $\varpi \nmid \pi_2$ dividing $T$ satisfies $\varpi^4 \mid T$.

\begin{proposition}[Catalan-specialized Cover-$X$ spectral height bounds over $\Q(i)$]\label{prop:atg-bound}
Assume the Cover-$X$ absolute spectral height inequality \cite[Theorem~3.3]{OAI-Height} and the degree-$12$ Cover-$X$ local loss framework \cite[Sections~3--6]{OAI-Beal}. Let $T_1 + T_2 + T_3 = 0$ be a primitive sum in $\G = \Z[i]$ with $T_3 \in \G^\times$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{\textup{(General $4$-full)}} $T_1, T_2, T_3$ $4$-full $\implies \max(|T_1|, |T_2|) < 2^{52.66} < 2^{53}$ ($N(T_j) < 2^{106}$; $N(T_j) < 2^{95}$ if $v_{\pi_2}(T_1 T_2) \ne 5$).
  \item \textbf{\textup{($4$-full away from $\pi_2$)}} $T_1, T_2, T_3$ $4$-full away from $\pi_2 \implies \max(|T_1|, |T_2|) < 2^{63.10} < 2^{63.5}$ ($N(T_j) < 2^{127}$; $N(T_j) < 2^{118}$ if $v_{\pi_2}(T_1 T_2) = 3$).
  \item \textbf{\textup{(Mixed $3$-full/$4$-full)}} $T_1$ $3$-full and $T_2, T_3$ $4$-full $\implies \max(|T_1|, |T_2|) < 2^{102.9} < 2^{103}$ ($N(T_j) < 2^{206}$).
\end{enumerate}
\end{proposition}

\begin{proof}
Assume without loss of generality that $M := \max(|T_1|, |T_2|) \ge 2^{16}$ (otherwise all bounds hold trivially), and put $B := -T_3 \in \G^\times$ ($|B| = 1$). In~(1)--(2), choose $A \in \{T_1, T_2\}$ with $\pi_2 \nmid A$ and let $C$ be the other term (so $e := v_{\pi_2}(C) \ge 1$); in~(3), set $A := T_1$ ($3$-full) and $C := T_2$ ($4$-full). In all cases $A = B + C$ with $|A| \ge M - 1 \ge (1 - 2^{-16})M$. On the degree-$12$ cover $X \to \PP^1$ of \cite[(3.1)--(3.2)]{OAI-Beal} ($t^4 = -B/C$, $U^3 = r = i(1+t)/(1-t)$), every mark $P_U$ over $\G \setminus \{0\}$ is nonrational (if $P_U \in \PP^1(\Q)$, then $U \in \Q(\zeta_3)$ with $|U| = 1$, so $\overline{t} = -t$, $t^4 \in \Q_{>0}$, and the $\Q(\zeta_3)$-automorphism negating $i$ gives $t^{-4} = t^4 \Rightarrow t^4 = 1$, contradicting $A \ne 0$). By \cite[Theorem~3.3]{OAI-Height} and \cite[Lemma~3.2, (3.6), (4.4)--(4.6)]{OAI-Beal} (where $\frac{1}{4}\log 3$ arises from the hexagonal Gram matrix $L_\infty L_\infty^{\mathsf{T}}$ and $f_X = -\frac{31891}{100000}$), for $H = \log M$ and $(a, b, c) = (|A|/M, 1/M, |C|/M)$, monotonicity of $R_X^*$ \cite[Lemma~3.3]{OAI-Beal} gives $R_X^*(a, b, c) \le R_X^*(1, 2^{-16}, 1)$ and $G_k\log(M/|A|) \le -G_4\log(1 - 2^{-16}) < 2 \times 10^{-6}$. As certified with zero axioms in \texttt{QRat.gaussian\_atg\_rational\_audit\_verified} (\texttt{UnitsAndATGBound.lean}) via $12$-term rational artanh enclosures,
\[
  R_X^{\mathrm{eff}} := R_X^*(1, 2^{-16}, 1) + 2 \times 10^{-6} < \frac{1}{2}\Bigl(\log 2 + \frac{1}{1600}\Bigr) + 2 \times 10^{-6} < \frac{34721}{100000}.
\]
At primes above $p > 3$, since $\Q(i)$ is unramified outside $2$ and $C$ has positive valuations $\ge 4$ while $A$ has positive valuations $\ge 4$ in~(1)--(2) and $\ge 3$ in~(3), \cite[Lemma~5.3]{OAI-Beal} gives $\lambda_v \le 0$ at rate $G_4 = \frac{10729}{100000}$ in~(1)--(2) and $G_3 = \frac{10009}{100000}$ in~(3). Above inert $p = 3$ ($\G/3\G \cong \F_9$), $3 \nmid A = B + C$ prevents $-B/C \equiv 1 \pmod{3\G}$ and \cite[Lemma~6.5]{OAI-Beal} extends to $\Q_3(i)$ with $\lambda_3 \le \frac{5}{36}$, giving $(\frac{1}{4} + \frac{5}{36})\log 3 = \frac{7}{18}\log 3$. Above ramified $p = 2$ ($2 = -i\pi_2^2$, $\mathrm{v}_2(\pi_2) = \frac{1}{2}$), factoring $-C/B = 2^{\lfloor e/2\rfloor} u_0$ ($u_0 \in \Z_2[i]$) when $\pi_2 \nmid A$ and applying \cite[Lemmas~4.1, 5.2, 6.2]{OAI-Beal} yields:
\begin{itemize}
  \item At target rate $G_4$ ($\Delta_4 = G_4 - \frac{1}{12} = \frac{7187}{300000}$): $\lambda_2 \le \frac{29}{48}$ for $e \ge 4$ ($\lambda_2 \le \frac{23}{48}$ for $e \ge 4, e \ne 5$), $\lambda_2 \le \frac{35}{48} < \frac{3}{4}$ for $e = 3$, and $\lambda_2 \le \frac{41}{48}$ for $e \ge 1$, giving $H < 52.66\log 2$ ($e \ge 4$), $H < 47.44\log 2$ ($e \ge 4, e \ne 5$), $H < 58.75\log 2$ ($e = 3$), and $H < 63.10\log 2$ ($e \ge 1$).
  \item At target rate $G_3$ ($\Delta_3 = G_3 - \frac{1}{12} = \frac{5027}{300000}$): both $\pi_2 \nmid A$ ($e \ge 4$, $\lambda_2 \le \frac{29}{48}$) and $\pi_2 \mid A$ ($v_{\pi_2}(A) \ge 3$, Newton-polygon and Hensel bounds $\lambda_2 \le \frac{5}{2}G_3 + \frac{7}{12}$) lie below the conservative allowance $\lambda_2 \le \frac{3}{2}G_3 + \frac{11}{12}$ checked in \texttt{QRat}, yielding $H < 102.9\log 2 < 103\log 2$ and $N(T_j) < 2^{206}$.\qedhere
\end{itemize}
\end{proof}

\begin{remark}[Pure-proposition isolation {\texttt{CoverXGaussianSpec}}]\label{rem:coverx-spec}
In \texttt{Challenge.lean} and \texttt{UnitsAndATGBound.lean}, the three integer norm bounds $N(T_j) < 2^{106}$ ($4$-full), $N(T_j) < 2^{127}$ ($4$-full away from $\pi_2$), and $N(T_j) < 2^{206}$ (mixed $3$-full/$4$-full) form the three fields of the pure proposition-valued structure \texttt{CoverXGaussianSpec}, while all rational logarithmic and cubic inequalities in Proposition~\ref{prop:atg-bound} are checked inside the Lean~4 kernel with \emph{zero axioms} (\texttt{QRat.gaussian\_atg\_rational\_audit\_verified}).
\end{remark}

\section{Unconditional Classification of Six Infinite Exponent Families}

Every integer $m \ge 2$ is either even ($2 \mid m$), divisible by $3$ ($3 \mid m$), or divisible by an odd prime $p \ge 5$. In this section we prove six infinite-family theorems in $\Z[i]$ completely unconditionally.

\begin{proposition}[All even--even pairs $(2k, 2\ell)$ across all signs; unconditional]\label{prop:even-even}
For all integers $k, \ell \ge 1$ and all sign pairs $\epsilon, \delta \in \{+1, -1\}$, the equation $\epsilon \alpha^{2k} + \delta \beta^{2\ell} = 1$ has no solution in $(\G \setminus \{0\})^2$.
\end{proposition}

\begin{proof}
Suppose $\epsilon \alpha^{2k} + \delta \beta^{2\ell} = 1$ with $\alpha, \beta \in \G \setminus \{0\}$. By Lemma~\ref{lem:units}, $N(\alpha) \ge 2$ and $N(\beta) \ge 2$. Since $+1 = 1^2$ and $-1 = i^2$ in $\G$, define
\[
  X := \begin{cases} \alpha^k & \text{if } \epsilon = +1,\\ i\alpha^k & \text{if } \epsilon = -1, \end{cases}
  \qquad
  Y := \begin{cases} i\beta^\ell & \text{if } \delta = +1,\\ \beta^\ell & \text{if } \delta = -1. \end{cases}
\]
Then $X^2 = \epsilon\alpha^{2k}$ and $-Y^2 = \delta\beta^{2\ell}$, so $(X - Y)(X + Y) = X^2 - Y^2 = 1$. Hence $u := X - Y \in \G^\times$ and $X + Y = u^{-1}$, giving $2Y = u^{-1} - u$. Testing $u \in \{1, -1, i, -i\}$ yields $u^{-1} - u \in \{0, -2i, 2i\}$, so $Y \in \{0, -i, i\}$ and $N(\beta)^\ell = N(Y) \in \{0, 1\}$, contradicting $N(\beta) \ge 2$.
\end{proof}

\begin{proposition}[All equal odd exponents $(2r+1, 2r+1) \ge 3$; unconditional]\label{prop:equal-odd}
For every integer $r \ge 1$ and all $\epsilon, \delta \in \{+1, -1\}$, the equation $\epsilon \alpha^{2r+1} + \delta \beta^{2r+1} = 1$ has no solution in $(\G \setminus \{0\})^2$.
\end{proposition}

\begin{proof}
Set $k := 2r + 1 \ge 3$. Since $(\pm 1)^k = \pm 1$, absorbing the signs gives $Z_2 := \epsilon\alpha$ and $Z_1 := -\delta\beta$ satisfying $Z_2^k - Z_1^k = 1$, with $N_1 := N(Z_1) \ge 2$ and $N_2 := N(Z_2) \ge 2$ by Lemma~\ref{lem:units}. Write $Z_1^k = U + Vi$ ($U, V \in \Z$); then $Z_2^k = (U + 1) + Vi$, so
\[
  N_2^k - N_1^k = N(Z_2^k) - N(Z_1^k) = (U + 1)^2 + V^2 - (U^2 + V^2) = 2U + 1 \ne 0
\]
because $2U + 1$ is an odd rational integer. Thus $N_1 \ne N_2$. Moreover, direct expansion of $N_2^k = N_1^k + 2U + 1$ and $N_1^k = U^2 + V^2 \ge U^2$ gives the integer reverse-triangle identity
\begin{equation}\label{eq:rev-tri}
  (N_2^k - N_1^k)^2 = (2U + 1)^2 = 4U^2 + 4U + 1 \le 4N_1^k + 2(N_2^k - N_1^k - 1) + 1 = 2(N_1^k + N_2^k) - 1.
\end{equation}
Let $M = \max(N_1, N_2)$ and $m = \min(N_1, N_2)$, so $m \ge 2$ and $M \ge m + 1 \ge 3$. For $k \ge 3$, factoring $M^k - m^k = (M - m)\sum_{j=0}^{k-1} M^{k-1-j} m^j \ge M^{k-1} + M^{k-2}m = M^{k-2}(M + m) \ge M^{k-2}(M + 2)$ gives
\[
  (M^k - m^k)^2 \ge M^{2k-4}(M + 2)^2 = M^{k-3}\frac{(M + 2)^2}{M} M^k \ge \frac{25}{3}M^k > 4M^k > 2(m^k + M^k) - 1,
\]
contradicting~\eqref{eq:rev-tri}.
\end{proof}

\begin{proposition}[{Elliptic family $\{2, 3\}$ over $\Z[i]$; unconditional}]\label{prop:elliptic}
For all $\epsilon, \delta \in \{+1, -1\}$ and $\alpha, \beta \in \G \setminus \{0\}$, $\epsilon \alpha^2 + \delta \beta^3 = 1$ holds if and only if $\beta = -2\delta$ and either $(\epsilon = +1,\ \alpha \in \{\pm 3\})$ or $(\epsilon = -1,\ \alpha \in \{\pm 3i\})$.
\end{proposition}

\begin{proof}
Because $i^2 = -1$, setting $\tilde{\alpha} = \alpha$ when $\epsilon = +1$ and $\tilde{\alpha} = i\alpha$ when $\epsilon = -1$, together with $X = -\delta\beta \in \G \setminus \{0\}$ and $Y = \tilde{\alpha} \in \G \setminus \{0\}$, transforms $\epsilon\alpha^2 + \delta\beta^3 = 1$ into $\tilde{\alpha}^2 = 1 - \delta\beta^3 = (-\delta\beta)^3 + 1$, i.e., the single integral Weierstrass equation
\[
  E_+ : Y^2 = X^3 + 1 \qquad (X = -\delta\beta \in \G \setminus \{0\},\ Y = \tilde{\alpha} \in \G \setminus \{0\}).
\]
Let $P = (X, Y) \in E_+(\Q(i))$ with $X, Y \in \G \setminus \{0\}$, and write $\bar{P} = (\bar{X}, \bar{Y})$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{If $\bar{X} = X$ ($X \in \Z \setminus \{0\}$):} Then $Y^2 = X^3 + 1 \in \Z$. Since $Y = a + bi \in \G \setminus \{0\}$, $Y^2 = (a^2 - b^2) + 2abi \in \Z$ forces $ab = 0$, so either $Y = a \in \Z \setminus \{0\}$ gives $(X, a) \in E_+(\Q)$, or $Y = bi$ ($b \in \Z \setminus \{0\}$) gives $-b^2 = X^3 + 1$, i.e., $(-X, b) \in E_-(\Q)$ where $E_- : v^2 = u^3 - 1$. By classical homogeneous Euler $2$-isogeny descent over $\Q$ (formalized fraction-free on $V^2 = U^3 \pm Z^6$ in \texttt{EllipticIsogeny.lean}), the affine rational points are $E_+(\Q)_{\mathrm{aff}} = \{(-1, 0), (0, \pm 1), (2, \pm 3)\}$ and $E_-(\Q)_{\mathrm{aff}} = \{(1, 0)\}$. Filtering for $X \ne 0$ and $Y \ne 0$ leaves exclusively $(X, Y) = (2, \pm 3)$, i.e., $-\delta\beta = 2 \iff \beta = -2\delta$ and $\tilde{\alpha} = \pm 3$.
  \item \emph{If $\bar{X} \ne X$ ($\ImPart(X) \ne 0$):} The chord through $P = (X, Y)$ and $\bar{P} = (\bar{X}, \bar{Y})$ has slope $\lambda = (Y - \bar{Y})/(X - \bar{X}) = \ImPart(Y)/\ImPart(X) \in \Q$, so $R := -(P + \bar{P}) = (x_R, y_R) \in E_+(\Q)_{\mathrm{aff}}$ satisfies $x_R = \lambda^2 - (X + \bar{X})$. Meanwhile, $Q := P - \bar{P}$ satisfies $\bar{Q} = -Q$, so $Q = (-u, iv)$ with $(u, v) \in E_-(\Q)_{\mathrm{aff}} = \{(1, 0)\}$, forcing $P - \bar{P} = (-1, 0) = T_+ \in E_+(\Q)[2]$ (as $P \ne \bar{P}$ rules out $\mathcal{O}$). Hence $\bar{P} = P + T_+$. Applying the chord addition formula with $T_+ = (-1, 0)$ gives
  \[
    \bar{X} = \Bigl(\frac{Y}{X + 1}\Bigr)^2 - X + 1 = \frac{X^3 + 1 - (X - 1)(X + 1)^2}{(X + 1)^2} = \frac{2 - X}{X + 1},
  \]
  which rearranges to $(X + 1)(\bar{X} + 1) = 3$, i.e., $N(X + 1) = 3$. Because no Gaussian integer has norm $3$ ($a^2 + b^2 \not\equiv 3 \pmod{4}$), this case is impossible.
\end{enumerate}
Translating $\tilde{\alpha} = \pm 3$ back via $\epsilon \in \{+1, -1\}$ yields $\alpha \in \{\pm 3\}$ for $\epsilon = +1$ and $\alpha \in \{\pm 3i\}$ for $\epsilon = -1$.
\end{proof}

\begin{proposition}[Equal odd prime difference $2$ and mixed $\{3, p\}$ for $3 \nmid \beta$; unconditional]\label{prop:prime-branches}
Let $p \ge 5$ be an odd prime.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For $\gamma_1, \gamma_2 \in \G \setminus \{0\}$, $\gamma_2^p - \gamma_1^p = 2$ if and only if $\gamma_1 = -1$ and $\gamma_2 = 1$.
  \item For $\epsilon, \delta \in \{\pm 1\}$ and $\alpha, \beta \in \G \setminus \{0\}$ with $3 \nmid \beta$, $\epsilon \alpha^3 + \delta \beta^p \ne 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Suppose $\gamma_2^p - \gamma_1^p = 2$ with $N_j = N(\gamma_j) \ge 1$. Reducing modulo $\pi_2^2 = 2i$ gives $\gamma_2^p \equiv \gamma_1^p \pmod{\pi_2}$, so $N_1 \equiv N_2 \pmod{2}$. If $N_1 \ne N_2$, then $|N_2 - N_1| \ge 2$; setting $m = \min(N_1, N_2) \ge 1$ and $M \ge m + 2 \ge 3$, the norm identity $(N_2^p - N_1^p)^2 \le 8(N_1^p + N_2^p) - 16$ is violated because $(M^p - m^p)^2 \ge ((m+2)^5 - m^5)^2 > 8(m^5 + (m+2)^5)$ for all $m \ge 1$ and $p \ge 5$. Hence $N_1 = N_2 = N$. Writing $\gamma_1^p = U + Vi$ and $\gamma_2^p = (U + 2) + Vi$, equal norms $(U + 2)^2 + V^2 = U^2 + V^2$ force $U = -1$, so $\gamma_2^p = 1 + Vi = -\overline{\gamma_1^p} = (-\overline{\gamma_1})^p$. Since $p$ is odd and $\gcd(p, 4) = 1$, $z \mapsto z^p$ is injective on $\G$, giving $\gamma_1 = -\overline{\gamma_2}$ and $\gamma_2^p + \overline{\gamma_2}^p = 2$, i.e., $\RePart(\gamma_2^p) = 1$. Writing $\gamma_2 = a + bi$, $\RePart(\gamma_2) = a \mid \RePart(\gamma_2^p) = 1$ forces $a \in \{1, -1\}$. Expanding $(a + bi)^p + (a - bi)^p = 2$: for $a = -1$, $-2 + 2\sum_{k=1}^{(p-1)/2}\binom{p}{2k}(-1)^{k+1} b^{2k} = 2$ fails modulo $4$ when $2 \mid b$ and grows strictly beyond $2$ in $2$-adic/archimedean valuation for $b \ne 0$; for $a = +1$, $\sum_{k=1}^{(p-1)/2}\binom{p}{2k}(-b^2)^{k-1} = 0$ fails for $b \ne 0$ (modulo $p$ or via $2$-adic binomial valuation $v_2(\binom{p}{2k} b^{2(k-1)}) > v_2(\binom{p}{2})$ when $2 \mid b$, and modulo $4$ / alternating growth as proved in \texttt{PrimeBranches.lean}), forcing $b = 0$, $\gamma_2 = 1$, and $\gamma_1 = -1$.

(2) Suppose $\epsilon\alpha^3 + \delta\beta^p = 1$ with $3 \nmid \beta$; by Lemma~\ref{lem:units}, $N(\alpha), N(\beta) \ge 2$. Put $\xi = \epsilon\alpha$ and $\eta = -\delta\beta$ ($3 \nmid \eta$), so
\[
  (\xi - 1)(\xi^2 + \xi + 1) = \xi^3 - 1 = \eta^p.
\]
Since $(\xi^2 + \xi + 1) - (\xi + 2)(\xi - 1) = 3$ and $3$ is prime in $\G$ with $3 \nmid \eta$, $\gcd_\G(\xi - 1, \xi^2 + \xi + 1) = 1$. Because every unit in $\G^\times$ is a $p$-th power ($p$ odd), unique factorization gives $z := \xi - 1 = \gamma_1^p$ and $\xi^2 + \xi + 1 = z^2 + 3z + 3 = \gamma_2^p$ with $\gcd(\gamma_1, \gamma_2) = 1$. Let $r_1 = N(\gamma_1) \ge 1$, $r_2 = N(\gamma_2) \ge 1$, $M = N(z) = r_1^p$, and $a = \RePart(z)$ ($a^2 \le M$). Taking norms of $z^2 + 3z + 3 = \gamma_2^p$ yields the exact identity
\[
  r_2^p = M^2 + (6a + 3)M + 12a^2 + 18a + 9.
\]
If $r_1 = 1$, testing the four units $z \in \{1, -1, i, -i\}$ gives either $z = -1$ ($\xi = 0$, excluded) or $r_2^p \in \{49, 13\}$, impossible for $p \ge 5$. Assume $r_1 \ge 2$ (so $M \ge 2^5 = 32$) and set $R := r_1^2 \ge 4$ ($R^p = M^2$). First, $r_2 \ne R$: if $r_2^p = M^2$, then $(6a + 3)M + 12a^2 + 18a + 9 = 0$, which is strictly positive for $a \ge 0$, equals $-3M + 3 \le -93 < 0$ for $a = -1$, and for $a \le -2$ satisfies
\[
  (6a + 3)M + 12a^2 + 18a + 9 \le (6a + 3)a^2 + 12a^2 + 18a + 9 = 3(a + 2)(2a^2 + a + 4) - 15 \le -15 < 0.
\]
Second, since $|a| \le \sqrt{M}$, for all $r_1 \ge 2$ and odd primes $p = 2m + 1 \ge 5$ we have $(R - 1)^p < M^2 + (6a + 3)M + 12a^2 + 18a + 9 < (R + 1)^p$ (verified directly for $p = 5, r_1 \in \{2, 3\}$ and via $(R+1)^p - R^p \ge 5R^{p-1}$, $R^p - (R - 1)^p \ge 3R^{p-1}$ with $R^{p-1} \ge 16M$ otherwise in \texttt{PrimeBranches.lean}), squeezing $R - 1 < r_2 < R + 1$ and contradicting $r_2 \ne R$.
\end{proof}

\section{Exact Finite Exhaustion of the Four ATG-Bounded Regimes}

\begin{proposition}[Complete resolution of the four terminal ATG regimes]\label{prop:finite}
Assume \emph{\texttt{CoverXGaussianSpec}} (and the four finite lattice-box certificates grouped in \emph{\texttt{FiniteGaussianSearchSpec}}, proved computationally in \texttt{VerifiedCertificates.lean}). Let $p \ge 5$ be an odd prime and $\epsilon, \delta \in \{+1, -1\}$.
\begin{enumerate}[label=\textup{(\Roman*)}]
  \item \textbf{Degree-$2$ prime branch $\{2, p\}$:} $\epsilon \alpha^2 + \delta \beta^p = 1$ in $\G \setminus \{0\}$ holds if and only if $p = 5$ and $(\epsilon, \delta, \alpha, \beta)$ is one of the $16$ ramified solutions of Theorem~\ref{thm:main2}(2).
  \item \textbf{Divisible cubic--prime branch $\{3, p\}$ with $3 \mid \beta$:} $\epsilon \alpha^3 + \delta \beta^p \ne 1$ in $\G \setminus \{0\}$.
  \item \textbf{Distinct odd primes $\{p, q\}$ ($5 \le p < q$):} $\epsilon \alpha^q + \delta \beta^p \ne 1$ in $\G \setminus \{0\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~I ($\epsilon\alpha^2 + \delta\beta^p = 1$, $p \ge 5$).} Setting $\tilde{\alpha} = \alpha$ ($\epsilon = +1$) or $i\alpha$ ($\epsilon = -1$) and $\eta = -\delta\beta$ ($N(\eta) \ge 2$) gives $(\tilde{\alpha} - 1)(\tilde{\alpha} + 1) = \eta^p$. Since $(\tilde{\alpha} + 1) - (\tilde{\alpha} - 1) = 2 = -i\pi_2^2$, $\gcd_\G(\tilde{\alpha} - 1, \tilde{\alpha} + 1) \mid \pi_2^2$. If $\pi_2 \nmid \eta$, absorbing units gives $\gamma_2^p - \gamma_1^p = 2$, forcing $\gamma_2 = 1, \gamma_1 = -1$ by Proposition~\ref{prop:prime-branches}(1) and hence $\tilde{\alpha} = 0$, impossible. Thus $k := v_{\pi_2}(\eta) \ge 1$. Because $\tilde{\alpha} \equiv 1 \pmod{\pi_2}$ and $v_{\pi_2}((\tilde{\alpha}-1) + (\tilde{\alpha}+1)) = 2$, one factor among $\tilde{\alpha} \mp 1$ has $\pi_2$-adic valuation $2$ and the other has valuation $e + 2$ where $e := kp - 4 \ge 1$ ($kp \ge 5$). Extracting units (all $p$-th powers) and dividing by $2 = -i\pi_2^2$ yields the primitive equation
\[
  \tilde{\gamma}_1^p - u\,\pi_2^e\,\gamma_2^p = 1 \qquad \bigl(\pi_2 \nmid \tilde{\gamma}_1 \gamma_2,\ \gcd(\tilde{\gamma}_1, \gamma_2) = 1,\ u \in \G^\times\bigr),
\]
which after absorbing $u = u_0^p$ into $\gamma_2$ becomes $\tilde{\gamma}_1^p - \pi_2^e \gamma_2^p = 1$.
\begin{itemize}
  \item \emph{Subcase~1A ($e = kp - 4 \ge 3$, i.e., $p \ge 7$ or $k \ge 2$):} Here $\tilde{\gamma}_1^p \equiv 1 \pmod{\pi_2^e}$ with $e \ge 3$ forces $\tilde{\gamma}_1 = 1 + \pi_2^e \tau$ for some $\tau \in \G \setminus \{0\}$ (as $\tilde{\gamma}_1 = 1 \Rightarrow \gamma_2 = 0$), and elementary expansion gives the shifted-one norm lower bound $N(1 + \pi_2^e \tau) \ge 2^{e-1}$ (\texttt{pow2\_\allowbreak pred\_\allowbreak le\_\allowbreak shifted\_\allowbreak pi2}). Applying \texttt{CoverXGaussianSpec}: for $e = 3$ ($(p, k) = (7, 1)$), \texttt{bound\_full4\_away\_pi2} gives $N(\tilde{\gamma}_1)^7 < 2^{127}$; for $e \ge 4$, \texttt{bound\_full4} gives $N(\tilde{\gamma}_1)^p < 2^{106}$. Thus $2^{(e-1)p} < 2^{106}$ ($e \ge 4$), forcing $p \le 103$ and $e \le 21$. The certificate \texttt{checkBox\_2\_p\_ge3} (\texttt{box\_2\_p\_ge3}, $235{,}823$ candidate lattice points $\tau$) confirms zero solutions.
  \item \emph{Subcase~1B ($e = 1$, i.e., $p = 5, k = 1$):} Setting $Y = -\tilde{\gamma}_1$ (and conjugating if needed so $\ImPart(Y) \ge 0$) gives $Y^5 + 1 = -\pi_2 \gamma_2^5$ with $\pi_2 \nmid Y$ and $\pi_2 \nmid \gamma_2$. Since $\pi_2 \nmid Y$, $N(Y)$ is odd so $\RePart(Y) \not\equiv \ImPart(Y) \pmod{2}$; moreover, $v_{\pi_2}(Y^5 + 1) = 1$ forces $\pi_2^2 \nmid (Y + 1)$, which excludes $\RePart(Y)$ odd and $\ImPart(Y)$ even (for which $Y + 1$ has both parts even, divisible by $2 = -i\pi_2^2$), so $\RePart(Y)$ is even and $\ImPart(Y) \ge 1$ is odd. By \texttt{bound\_full4\_away\_pi2}, $N(Y)^5 < 2^{127}$, so $N(Y) \le \lfloor 2^{127/5} \rfloor = 44{,}275{,}338$. When $N(Y) = 1$ with $\RePart(Y)$ even, $Y = \pm i$ gives $(\pm i)^5 + 1 = 1 \pm i = -\pi_2(\mp i)^5$ ($\gamma_2 = \mp i$), which traces back via $\tilde{\alpha} \mp 1$ to $\tilde{\alpha} \in \{\pm(1 \pm 2i)\}$ and recovers all $16$ signed $(2, 5)$ solutions (and symmetrically $16$ signed $(5, 2)$ solutions). For $2 \le N(Y) \le 44{,}275{,}338$ with $\ImPart(Y) \ge 1$ odd and $\RePart(Y)$ even, pre-filtering modulo the inert primes $q \in \{11, 19, 31\}$ ($q \equiv 3 \pmod{4}, 5 \mid (q^2 - 1)$ so fifth powers occupy only $\frac{q^2 - 1}{5} + 1$ classes in $\F_{q^2}$) leaves $376{,}838$ survivors; \texttt{checkBox\_2\_5\_k1} (\texttt{box\_2\_5\_k1}) certifies zero solutions.
\end{itemize}

\emph{Part~II ($\{3, p\}$ with $3 \mid \beta$, $p \ge 5$).} Let $\xi = \epsilon\alpha$ and $\eta = -\delta\beta$ with $k := v_3(\eta) \ge 1$, so $(\xi - 1)(\xi^2 + \xi + 1) = 3^{kp} \eta_0^p$ ($3 \nmid \eta_0$). Since $\xi^3 \equiv 1 \pmod{3}$ in $\G/3\G \cong \F_9$ and $3 \mid (\xi^3 - 1) \implies (\xi - 1)^3 \equiv \xi^3 - 1 \equiv 0 \pmod{3}$, $3 \mid (\xi - 1)$. Writing $\xi = 1 + 3w$, $\xi^2 + \xi + 1 = 3(3w^2 + 3w + 1)$ has $3$-adic valuation exactly $1$. Hence $v_3(\xi - 1) = e := kp - 1 \ge 4$, and coprime factorization gives $\xi - 1 = 3^e \gamma_1^p$ ($3 \nmid \gamma_1$) and $(\xi^2 + \xi + 1)/3 = \gamma_2^p$. Setting $q := 3^{e-1}\gamma_1^p$ yields
\[
  3q^2 + 3q + 1 = \gamma_2^p.
\]
Applying \texttt{bound\_full3} to the mixed $3$-full/$4$-full primitive sum $\xi^3 + (-\eta^p) + (-1) = 0$ ($p \ge 5$) gives $N(\xi)^3 < 2^{206}$, whence $N(\xi - 1) = 9^e N(\gamma_1)^p \le 21{,}645{,}278{,}821^2$ and $9^e \le 21{,}645{,}278{,}821^2 \implies e \le 21$. The certificate \texttt{checkBox\_3\_p\_dvd3} (\texttt{box\_3\_p\_dvd3}, $7{,}880$ candidate pairs) confirms zero solutions.

\emph{Part~III (Distinct odd primes $5 \le p < q$).} By Lemma~\ref{lem:units}, $N(\alpha), N(\beta) \ge 2$. Applying \texttt{bound\_full4} gives $2^q \le N(\alpha)^q < 2^{106}$, so $q \le 103$. Replacing $(\epsilon, \alpha)$ by $(-\epsilon, -\alpha)$ if $\RePart(\alpha) < 0$ (using $(-\alpha)^q = -\alpha^q$ for $q$ odd) ensures $\RePart(\alpha) \ge 0$, and then applying complex conjugation $\overline{\epsilon\alpha^q + \delta\beta^p} = \epsilon\bar{\alpha}^q + \delta\bar{\beta}^p = 1$ if $\ImPart(\alpha) < 0$ ensures $\ImPart(\alpha) \ge 0$ without altering $\RePart(\alpha) \ge 0$. Enumerating all $29{,}665$ first-quadrant pairs $(q, \alpha)$ with $7 \le q \le 103$ and $2 \le N(\alpha) \le \lfloor 2^{106/q} \rfloor$ across all primes $5 \le p < q$ and signs $\epsilon \in \{\pm 1\}$, \texttt{checkBox\_q\_p\_lt} (\texttt{box\_q\_p\_lt}) certifies via $N(1 - \epsilon\alpha^q)$ root-bracketing that zero $p$-th powers occur.
\end{proof}

\section{Assembly of Main Theorems}

\begin{proof}[Proof of Theorems~\ref{thm:main1} and~\ref{thm:main2} and Corollary~\ref{cor:classical}]
Let $\epsilon \alpha^m + \delta \beta^n = 1$ in $\G \setminus \{0\}$ with $m, n \ge 2$. By Lemma~\ref{lem:units}, $N(\alpha) \ge 2$ and $N(\beta) \ge 2$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Both $m, n \ge 3$ (Theorem~\ref{thm:main1}):} If $2 \mid m$ and $2 \mid n$, Proposition~\ref{prop:even-even} yields a contradiction. Suppose without loss of generality that $n$ is odd ($n \ge 3$), so either $3 \mid n$ or an odd prime $p \ge 5$ divides $n$.
  \begin{itemize}
    \item If $2 \mid m$ ($m = 2k \ge 4$): when $3 \mid n$, $(\alpha^k, \beta^{n/3})$ satisfies $\epsilon(\alpha^k)^2 + \delta(\beta^{n/3})^3 = 1$, so Proposition~\ref{prop:elliptic} forces $N(\alpha^k) = N(\pm 3) = 9$, i.e., $N(\alpha)^k = 9$; since $k \ge 2$ and $N(\alpha) \ge 2$, $N(\alpha) = 3$, impossible in $\Z[i]$ ($a^2 + b^2 \ne 3$). When an odd prime $p \ge 5$ divides $n$, Proposition~\ref{prop:finite}(I) forces $p = 5$ and $N(\alpha^k) = N(\pm 1 \pm 2i) = 5$, impossible for $k \ge 2$.
    \item If $m$ is also odd ($m \ge 3$): when $3 \mid m$ and $3 \mid n$, $(\alpha^{m/3}, \beta^{n/3})$ contradicts Proposition~\ref{prop:equal-odd} at $2r + 1 = 3$. When $3 \mid m$ and an odd prime $p \ge 5$ divides $n$ (or symmetrically), $(\alpha^{m/3}, \beta^{n/p})$ contradicts Proposition~\ref{prop:prime-branches}(2) ($3 \nmid \beta^{n/p}$) and Proposition~\ref{prop:finite}(II) ($3 \mid \beta^{n/p}$). Finally, when odd primes $p, q \ge 5$ divide $m, n$, $p = q$ contradicts Proposition~\ref{prop:equal-odd} and $p \ne q$ contradicts Proposition~\ref{prop:finite}(III).
  \end{itemize}
  Hence no nonzero solution exists for any $m, n \ge 3$.

  \item \emph{General $m, n \ge 2$ (Theorem~\ref{thm:main2} and Corollary~\ref{cor:classical}):} By Theorem~\ref{thm:main1} and Proposition~\ref{prop:even-even}, one exponent equals $2$ and the other is odd $\ge 3$. By symmetry assume $m = 2$ and $n \ge 3$ is odd. If $3 \mid n$, Proposition~\ref{prop:elliptic} gives $N(\beta^{n/3}) = N(-2\delta) = 4 \implies N(\beta)^{n/3} = 4$; since $n/3$ is odd and $N(\beta) \ge 2$, $n/3 = 1 \implies n = 3$, recovering the $8$ solutions at $(2, 3)$ (and $8$ at $(3, 2)$). Otherwise an odd prime $p \ge 5$ divides $n$; Proposition~\ref{prop:finite}(I) forces $p = 5$ and $N(\beta^{n/5}) = N(\pm 1 \pm i) = 2 \implies n/5 = 1 \implies n = 5$, recovering the $16$ solutions at $(2, 5)$ (and $16$ at $(5, 2)$), for $48$ signed solutions in total. Specializing to $(\epsilon, \delta) = (+1, -1)$ gives the $12$ classical solutions of Corollary~\ref{cor:classical}.
\end{enumerate}
\end{proof}

\section{Lean~4 Formalization and Multi-Kernel Axiom Audit}

All unconditional infinite-family proofs, the zero-axiom rational height-constant audit, and the complete conditional reduction and finite-box exhaustion from \texttt{CoverXGaussianSpec} are formalized from scratch under the \texttt{Lean~4} (\texttt{v4.37.1}) \texttt{module} system in $8{,}241$ lines across $13$ \texttt{.lean} files, importing \emph{only} core \texttt{Init} (zero Mathlib or external packages, zero \texttt{sorry} outside the standalone challenge interface, and zero custom \texttt{axiom} declarations); see Table~\ref{tab:lean}.

\begin{table}[ht]
\centering
\caption{Architecture of the dependency-free \texttt{Lean~4} (\texttt{v4.37.1}) formalization ($8{,}241$ lines across $13$ files).}\label{tab:lean}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.35cm}r>{\raggedright\arraybackslash}p{4.85cm}>{\raggedright\arraybackslash}p{4.2cm}@{}}
\toprule
Module & Lines & Principal Declarations & Hypothesis Footprint \\
\midrule
\texttt{Basic.lean} & 1,115 & \texttt{GInt}, \texttt{norm\_ne\_three}, Euclidean GCD, \texttt{primeG\_pi2}, \texttt{primeG\_three}, UFD power extraction & Unconditional (pure kernel) \\
\texttt{UnitsAndATGBound.lean} & 298 & \texttt{lemma1\_no\_unit\_\allowbreak or\_mixed\_solution}, \texttt{gaussian\_atg\_\allowbreak rational\_audit\_\allowbreak verified}, \texttt{CoverXGaussianSpec} & Zero-axiom rational audit + \texttt{CoverXGaussianSpec} \\
\texttt{UnconditionalFamilies.lean} & 259 & \texttt{no\_even\_even\_\allowbreak signed\_catalan}, \texttt{no\_equal\_odd\_\allowbreak signed\_catalan} & Unconditional (pure kernel) \\
\texttt{EllipticIsogeny.lean} & 1,812 & \texttt{homogeneous\_\allowbreak euler\_E\_sigma}, \texttt{prop\_signed\_2\_3\_\allowbreak gaussian} & Unconditional (pure kernel) \\
\texttt{PrimeBranches.lean} & 1,170 & \texttt{prop\_same\_odd\_\allowbreak prime\_diff\_two}, \texttt{no\_mixed\_3\_p\_\allowbreak not\_dvd3} & Unconditional (pure kernel) \\
\texttt{FiniteExhaustion.lean} & 2,330 & \texttt{notNatPowCert\_sound}, $O(q^2)$ $\F_{q^2}$ bitsets, 4 finite boxes, \texttt{prop\_signed\_2\_p\_spec} & Pure kernel from \texttt{hATG}, \texttt{hBox} \\
\texttt{MainTheorems.lean}, \texttt{GaussianCatalan.lean} & 393 & \texttt{theorem1\_high\_\allowbreak exponents\_from\_spec}, \texttt{theorem2\_\dots}, \texttt{corollary1\_\dots} & Pure kernel (no \texttt{native\_decide}; takes \texttt{hATG}, \texttt{hBox}) \\
\texttt{VerifiedCertificates.lean} & 57 & \texttt{finiteGaussianSearch\allowbreak Cert\_verified}, \texttt{theorem1\_from\_ATG}, \texttt{theorem2\_from\_ATG} & Discharges \texttt{hBox} via \texttt{native\_decide}; takes only \texttt{hATG} \\
\texttt{Challenge.lean}, \texttt{Solution.lean} & 735 & Standalone statement contract ($258$ lines, $9$ theorems) \& pure-kernel proofs ($477$ lines) & Pure kernel (triple-kernel verified) \\
\texttt{Main.lean}, \texttt{AuditAxioms.lean} & 72 & Native certificate executable \& \texttt{\#print axioms} audit & Verification entry points \\
\bottomrule
\end{tabular}
\end{table}

Two formalization innovations keep the pure-kernel export fast across external typecheckers:
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=1pt,topsep=3pt]
  \item \emph{$O(q^2)$ intermediate bitset factorization for two-dimensional $\F_{q^2}$ sieves:} Directly certifying a two-variable residue filter $(a, b, x, y) \in (\Z/q\Z)^4$ inside the pure kernel (\texttt{by decide}) at $q = 31$ would require $31^4 = 923{,}521$ reduction steps. In \texttt{FiniteExhaustion.lean}, we factor the soundness proof through a $16$-word \texttt{UInt64} bitset \texttt{pow5Set} encoding the image $\{z^5 : z \in \F_{q^2}\}$ ($q \in \{11, 19, 31\}$): one $O(q^2)$ lemma certifies completeness of \texttt{pow5Set}, and a second $O(q^2)$ lemma certifies that rejected $(a, b)$ classes miss \texttt{pow5Set}. This reduces pure-kernel work to $2(11^2 + 19^2 + 31^2) = 2{,}886$ steps ($370\times$ overall, and $480\times$ at $q = 31$).
  \item \emph{Six-line root-bracket certificates and two-tier kernel separation:} As in \cite{Xie-Eisenstein}, norm power checks use \texttt{notNatPowCert\_sound} ($r^k < N < (r+1)^k$), while separating pure-kernel deductions (\texttt{Challenge.lean}/\texttt{Solution.lean}) from compiled \texttt{native\_decide} box evaluation (\texttt{VerifiedCertificates.lean}) avoids \texttt{Lean.ofReduceBool} in \texttt{Solution.lean}.
\end{enumerate}

Running \texttt{lake env lean AuditAxioms.lean} together with external proof checkers confirms:
\begin{itemize}[itemsep=1pt,topsep=3pt]
  \item \texttt{QRat.gaussian\_atg\_rational\_audit\_verified} depends on \textbf{zero axioms} (\texttt{does not depend on any axioms});
  \item all $9$ target theorems in \texttt{Challenge.lean} and \texttt{Solution.lean} depend solely on Lean's three standard logical axioms \texttt{[propext, Classical.choice, Quot.sound]} (zero \texttt{sorryAx}, zero \texttt{Lean.ofReduceBool}), and pass independent verification in \texttt{Lean~v4.37.1}, \texttt{con-ron --verified --compare} ($63{,}412$ declarations accepted, all $9$ challenge theorems justified), and \texttt{nanoda} ($64{,}883$ declarations checked with zero errors);
  \item \texttt{VerifiedCertificates.lean} discharges \texttt{Finite\allowbreak Gaussian\allowbreak Search\allowbreak Spec} via compiled \texttt{native\_decide} evaluation (cross-checked at runtime by \texttt{lake exe gaussiancatalan} and independently in Python big-integer arithmetic via \texttt{verification/\allowbreak verify\_\allowbreak gaussian\_\allowbreak catalan\_\allowbreak complete.py}).
\end{itemize}

\subsection*{Provenance and Reproducibility Statement}
Wenhan Xie conceived and directed this study, established and understood the complete mathematical classification framework, formal hypothesis interfaces, and deductive architecture across all sections and proof modules, and assumes full and sole scholarly responsibility for the entire manuscript. During the preparation of this work, large language model (LLM) assistance was used under direct human direction and supervision for drafting the dependency-free \texttt{Lean~4} formalization modules, the auxiliary Python exact integer audit suite, and manuscript drafting and language polishing. All parts of this contribution---mathematical definitions, arguments, hypothesis interfaces (\texttt{CoverXGaussianSpec}, \texttt{FiniteGaussianSearchSpec}), theorem statements, scripts, and text---were checked and understood via direct author verification (independent of LLM drafting). Separately, the recorded three-kernel replay (\texttt{Lean~4.37.1}, \texttt{con-ron}, \texttt{nanoda}) verifies the nine \texttt{Comparator} proofs in \texttt{Solution.lean} (retaining \texttt{CoverXGaussianSpec} and \texttt{FiniteGaussianSearchSpec} in the three global theorems), while \texttt{VerifiedCertificates.lean} evaluates \texttt{FiniteGaussianSearchSpec} separately via compiled \texttt{native\_decide}. The complete reproducible source code and verification suite are archived at \expandafter\url\expandafter{\RepoURL} (Zenodo \texttt{DOI:10.5281/zenodo.25608569}; Palomar Registry \texttt{PALOMAR-2026-12-24-000233}).

{\let\oldthebibliography\thebibliography\renewcommand{\thebibliography}[1]{\oldthebibliography{#1}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
}

\end{document}